\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb,amsthm}
\usepackage[margin=28mm]{geometry}
\usepackage{enumitem,xcolor}
\usepackage[colorlinks,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem*{inputG}{Input}
\theoremstyle{definition}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Q}{\mathbf{Q}}
\newcommand{\R}{\mathbf{R}}
\newcommand{\C}{\mathbf{C}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\Frob}{\mathrm{Frob}}
\setlist{itemsep=2pt,topsep=4pt}

\title{Remarks on Artin and Serre's conjectures}
\author{L.~Demb\'el\'e, L.~Dieulefait, N.~Freitas and A.~Pacetti}
\date{23 December 2026}

\begin{document}
\maketitle

\begin{abstract}
\noindent Recent preprints of Chen \cite{ChJ} and Goel \cite{Go} contain, for every
unitary representation without fixed vectors of a certain compact group which surjects
onto $\Gal(L/\Q)$, for $L/\Q$ an arbitrary finite Galois extension, two estimates for
sums over primes: a two-sided bound of size $\sqrt x\log^2x$ and a one-sided bound on the
critical line. A special case of the main analytic theorem of \cite{ChJ} is that Artin
$L$-functions over any number field, divided by the appropriate power of the Dedekind
zeta function, are holomorphic and nonvanishing on $\re s>\tfrac12$. The completed
statement is drawn in \cite{Go} only for representations of Galois groups of
extensions of totally real or CM fields, with a further input from potential
automorphy. We record that the estimates imply the completed statement in general: for every
number field $F$ and every nontrivial irreducible Artin representation $\rho$ of $G_F$,
the completed function $\Lambda(s,\rho)$ is entire and all its zeros lie on
$\re s=\tfrac12$. The two-sided bound alone gives holomorphy and nonvanishing away from the critical
line, by the classical equivalence with the Riemann hypothesis; the one-sided bound is used only
to exclude poles on that line. The deduction is short and uses only Brauer's theorem. By the
converse theorems for $\mathrm{GL}_2$ and $\mathrm{GL}_3$ it follows that irreducible
Artin representations of $G_\Q$ of dimension $2$ and $3$ are automorphic. For an
abelian variety over $\Q$ with real multiplication, potential modularity gives the
meromorphic continuation and the functional equation of the $L$-functions of its
two-dimensional Galois representations and of their twists by Dirichlet characters,
but it does not exclude poles. The estimates of \cite{Go} exclude them, by the same
argument as for Artin $L$-functions. Together these are the hypotheses of Weil's
converse theorem \cite{We}, in the adelic form of Jacquet and Langlands \cite{JL}, so
these varieties are modular. This is known unconditionally, by the work of
Khare--Wintenberger and Ribet; the point is that here it follows from the estimates and
the converse theorem, without Serre's conjecture. Combined with a chain of congruences between compatible systems
which makes the determinant cyclotomic, this gives a proof of Serre's modularity
conjecture over $\Q$ which uses the estimates only as stated in \cite{Go} and no
discriminant bounds. We also record a statement for the even residual representations
which are reductions of Artin representations. We do not verify the
estimates. The results are conditional on them.
\end{abstract}

\section{Introduction}

In December 2026 a series of preprints announced estimates of square root quality for
sums of Frobenius traces over the primes, obtained by a new method of arithmetic
intersection theory: for elliptic curves over $\Q$ \cite{O}, for elliptic curves over
arbitrary number fields \cite{ChJ}, for newforms of weight two \cite{Ch}, and for abelian
varieties with real multiplication \cite{Go}. We have not verified these estimates. The
purpose of this note is to record what they imply for two classical conjectures: Artin's
conjecture on the holomorphy of Artin $L$-functions, and Serre's modularity conjecture
over $\Q$. All our results are conditional on two inputs, called \textup{(G)} and
\textup{(G$_2$)} below, which are statements taken from \cite{ChJ} and \cite{Go}.

\subsection*{Artin $L$-functions}
The input \textup{(G)}, stated in Section \ref{sec:artin}, concerns a compact group
which surjects onto $\Gal(L/\Q)$ for a finite Galois extension $L/\Q$. For every unitary
representation of this group without fixed vectors it gives two estimates: a two-sided
bound of size $\sqrt x\log^2x$ for the sum of the traces over the prime powers up to
$x$, and a one-sided bound for a smoothed sum on the critical line. We show that
\textup{(G)} implies the following (Theorem \ref{thm:Q} and Corollary \ref{cor:F}): for
every number field $F$ and every nontrivial irreducible Artin representation $\rho$ of
$G_F$, the completed function $\Lambda(s,\rho)$ is entire and all its zeros lie on the
line $\re s=\tfrac12$. This is Artin's conjecture together with the generalized Riemann
hypothesis for Artin $L$-functions. The proof has three steps. The two-sided bound shows
that $\Lambda(s,\rho)$ is holomorphic and nonvanishing on $\re s>\tfrac12$; this step is
already in \cite{ChJ}. The functional equation, which is Brauer's theorem, gives the
same on $\re s<\tfrac12$. The one-sided bound excludes poles on the critical line. By
the converse theorems for $\mathrm{GL}_2$ and $\mathrm{GL}_3$ it follows that the
irreducible Artin representations of $G_\Q$ of dimension two and three are automorphic
(Corollary \ref{cor:aut}).

\subsection*{Abelian varieties with real multiplication}
Let $A$ be a simple abelian variety over $\Q$ such that $E=\mathrm{End}^0_\Q(A)$ is a
totally real field of degree $\dim A$. To each embedding $\sigma$ of $E$ is attached a
two-dimensional Galois representation $V_\sigma$. The input \textup{(G$_2$)}, stated in
Section \ref{sec:rm}, consists of the same two estimates for $V_\sigma$ twisted by
Dirichlet characters. We show that \textup{(G$_2$)} implies that $A$ is modular
(Theorem \ref{thm:rm}). The proof combines three ingredients, none of which suffices
alone.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Potential modularity.} By the theorems of Taylor and of Barnet-Lamb, Gee,
Geraghty and Taylor \cite{Ta,BLGGT}, the representation $V_\sigma$ becomes modular over
a totally real Galois extension of $\Q$. By Brauer's theorem this gives the meromorphic
continuation and the functional equation of $L(s,V_\sigma\otimes\chi)$ for every
Dirichlet character $\chi$. It does not exclude poles.
\item \emph{The analytic estimates.} The input \textup{(G$_2$)} shows that these
functions have no poles, by the three steps used for Artin $L$-functions, with the
functional equation of \textup{(1)} in place of Brauer's.
\item \emph{The converse theorem.} Over $\Q$ the converse theorem of Weil \cite{We},
in the adelic form of Jacquet and Langlands \cite{JL}, requires only the twists by
Dirichlet characters. By \textup{(1)} and \textup{(2)} its hypotheses hold, and it gives
a newform $f$ of weight two such that $A$ is isogenous to $A_f$.
\end{enumerate}
The modularity of these abelian varieties is known unconditionally: it follows from
Serre's conjecture, proved by Khare and Wintenberger \cite{KW}, by a theorem of Ribet
\cite{Ri92}. The point of Theorem \ref{thm:rm} is that its proof does not use Serre's
conjecture, so that it can be used to prove it.

\subsection*{Serre's conjecture}
We deduce that \textup{(G$_2$)} implies Serre's modularity conjecture over $\Q$
(Theorem \ref{thm:serre}): every odd, absolutely irreducible representation
$\bar\rho:G_\Q\to\mathrm{GL}_2(\overline{\mathbf F}_p)$ is modular. If the image of
$\bar\rho$ is solvable this follows from the theorem of Langlands and Tunnell. Otherwise
$\bar\rho$ has a lift $V$ of weight two, which is potentially modular, and by an
argument of Snowden $V$ occurs in the Tate module of an abelian variety over $\Q$. If
the determinant of $V$ is the cyclotomic character, this abelian variety has real
multiplication (Lemma \ref{lem:rm}) and Theorem \ref{thm:rm} applies. After a twist,
$\bar\rho$ has a lift with cyclotomic determinant if and only if a certain finite set
of primes attached to $\det\bar\rho$ is empty, which is always the case in
characteristic two. In general
we reduce to characteristic two by a short chain of congruences between compatible
systems, taken from the first steps of the simplified proof of Serre's conjecture in
\cite{DP} (Proposition \ref{prop:chain}).

In the proof of Khare and Wintenberger, and in its simplified form \cite{DP}, the chain
of congruences removes the primes from the level and reduces the weight, down to base
cases which rest on bounds for discriminants. Here the chain is used only to correct the
determinant, and all the rest is replaced by Theorem \ref{thm:rm}, that is, by potential
modularity, the analytic estimates and the converse theorem. No discriminant bound is
used. The existence of lifts and of compatible systems and the modularity lifting
theorems are still used along the chain. Over a totally real field other than $\Q$ the
converse theorem requires twists by Hecke characters of infinite order, which the
estimates do not cover; a different argument for that case, with the same analytic
input, is given in \cite{DDFP}.

\subsection*{Organization}
Section \ref{sec:artin} states the input \textup{(G)} and the results on Artin
$L$-functions, which are proved in Section \ref{sec:proofs}. Section \ref{sec:rm}
contains the modularity of abelian varieties with real multiplication and the proof of
Serre's conjecture. Section \ref{sec:remarks} collects remarks: a comparison with what
is stated in \cite{ChJ} and \cite{Go} (Remark \ref{rem:go}; see also
Remark \ref{rem:scope}), the status of the inputs (Remark \ref{rem:status}), and the
cases of automorphy which are new (Remark \ref{rem:aut}).

\section{Artin \texorpdfstring{$L$}{L}-functions}\label{sec:artin}

Let $K/\Q$ be a finite Galois extension and $\rho$ a complex representation of
$\Gal(K/\Q)$ with character $\chi_\rho$. Write $L(s,\rho)$ for its Artin $L$-function and
$\Lambda(s,\rho)$ for the completed function, with gamma factors and conductor. By
Brauer's theorem \cite{Br}, $\Lambda(s,\rho)$ is meromorphic on $\C$ and satisfies
$\Lambda(s,\rho)=W(\rho)\Lambda(1-s,\bar\rho)$ with $|W(\rho)|=1$.

\begin{inputG}[\textup{G}]
This is the conjunction of \cite[Proposition 2.1]{Go} and \cite[Theorem 2.2]{Go},
applied over the base field $\Q$ to a list consisting of one elliptic curve, with the
finite Galois extension $L/\Q$ chosen to contain $K$. Explicitly: there are a finite
set $S$ of primes, containing the primes ramified in $L$, a compact group $H$ with a surjection $H\to\Sigma=\Gal(L/\Q)$, and
random variables $h_p$ with values in $H$, for $p\notin S$, whose image in $\Sigma$ is an
arithmetic Frobenius element at a place above $p$, such that for every continuous finite-dimensional
unitary representation $U$ of $H$ without nonzero fixed vectors, with
$b(p,j)=\mathbf E\,\Tr U(h_p^j)$, where $\mathbf E$ denotes expectation, and
$\lambda=j\log p$,
\begin{equation}\label{eq:one}
\re\sum_{\substack{p\notin S,\ j\ge1\\ \lambda<X}}(X-\lambda)(\log p)\,b(p,j)\,e^{-(1/2+it)\lambda}\ \le\ C_U\,X\log(2+|t|)
\qquad(X\ge1,\ t\in\R),
\end{equation}
\begin{equation}\label{eq:two}
\sum_{\substack{p\notin S\\ p^j\le x}}(\log p)\,b(p,j)\ \ll_U\ \sqrt x\,\log^2(2x),
\end{equation}
and the series $\sum_{p,j}b(p,j)p^{-js}/j$ converges locally uniformly for $\re s>\tfrac12$.
\end{inputG}

The construction of \cite{Go} starts from a finite list of abelian varieties. The list
is arbitrary; if it is empty, an elliptic curve which plays no further role is
adjoined; and $L$ may contain any prescribed finite
extension of $\Q$. So (G) is a special case of what is stated there. The last
assertion of (G) follows from \eqref{eq:two} by partial summation.

For lists of elliptic curves these statements are already in \cite{ChJ}, of which
\cite[Section 2]{Go} is the extension to abelian varieties with real multiplication.
The group is the group $K$ of \cite[\S4.1]{ChJ}, which sits in an exact sequence
$1\to N\to K\to\Sigma\to1$ with $\Sigma=\Gal(L/\Q)$ and $L$ any sufficiently large finite
Galois extension of $\Q$. The elements are those of \cite[Corollary 3.5]{ChJ}, whose
image in $\Sigma$ is the arithmetic Frobenius. The bound \eqref{eq:two} and the
convergence of the series are \cite[Theorem 12.1]{ChJ}, and \eqref{eq:one} is the
inequality (12.6) in its proof. So Theorem \ref{thm:Q} and its corollaries depend only
on \cite{ChJ}.

\begin{thm}\label{thm:Q}
Assume \textup{(G)}. Let $\rho$ be a nontrivial irreducible representation of
$\Gal(K/\Q)$. Then $\Lambda(s,\rho)$ is entire, and all its zeros lie on $\re s=\tfrac12$.
\end{thm}

\begin{cor}\label{cor:F}
Assume \textup{(G)} for every $K$. Let $F$ be a number field and $\rho$ a nontrivial
irreducible Artin representation of $G_F$. Then $\Lambda(s,\rho)$ is entire and all its
zeros lie on $\re s=\tfrac12$. For an arbitrary Artin representation $\rho$ of $G_F$,
$\Lambda(s,\rho)/\Lambda_F(s)^{e}$ is entire with all zeros on the line, where
$e=\dim\rho^{G_F}$ and $\Lambda_F$ is the completed Dedekind zeta function.
\end{cor}

\begin{cor}\label{cor:aut}
Assume \textup{(G)} for every $K$. Let $\rho$ be an irreducible Artin representation of
$G_\Q$ of dimension $n=2$ or $n=3$. Then there is a cuspidal automorphic representation
$\pi$ of $\mathrm{GL}_n(\mathbf A_\Q)$ such that $\pi_v$ corresponds to $\rho|_{G_{\Q_v}}$
under the local Langlands correspondence at every place $v$.
\end{cor}

Thus (G) for every $K$ implies Artin's holomorphy conjecture over every number field, and the
generalized Riemann hypothesis for the $L$-function of every Artin representation
which does not contain the trivial representation. For Dedekind zeta functions it reduces the Riemann hypothesis for
$\zeta_F$ to that for $\zeta$: indeed $\zeta_F/\zeta$ is the $L$-function of
$\Ind_{G_F}^{G_\Q}1-1$, which does not contain the trivial representation.

The three parts of (G) play different roles. The bound \eqref{eq:two} for $U=\rho$ is
the classical form of the Riemann hypothesis for $L(s,\rho)$, together with the absence
of poles in $\re s>\tfrac12$: by partial summation it gives the convergence of $-L'/L$
there, which is Step~1 below. The one-sided estimate \eqref{eq:one} is used only in
Step~3, to exclude poles on the critical line. Step~1 is stated in
\cite[Theorem 1.3]{ChJ}, see Remark \ref{rem:go}. What we add is that the functional
equation needed to pass to $\re s<\tfrac12$ is Brauer's, with no condition on the
signature of the fields, and that the one-sided estimate then excludes poles on the
line as in \cite{Go}.

\section{Proofs of the results on Artin \texorpdfstring{$L$}{L}-functions}\label{sec:proofs}

\begin{proof}[Proof of Theorem \ref{thm:Q}]
Let $U$ be the inflation of $\rho$ to $H$ through $H\to\Sigma\to\Gal(K/\Q)$. It is
irreducible and nontrivial, so it has no fixed vectors. For $p\notin S$ the image of
$h_p$ in $\Gal(K/\Q)$ is a Frobenius element at $p$, so
\[
b(p,j)=\chi_\rho(\Frob_p^{\,j}).
\]
Since $S$ contains the primes ramified in $K$, the series in (G) is the logarithm
of the partial $L$-function $L^S(s,\rho)=\prod_{p\notin S}\det(1-\rho(\Frob_p)p^{-s})^{-1}$.

\emph{Step 1: the half-plane $\re s>\tfrac12$.} By (G) the logarithm converges locally
uniformly there, so $L^S(s,\rho)$ is holomorphic and nonvanishing. The Euler factors at
$p\in S$ have the form $\det(1-A_pp^{-s})^{-1}$, with $A_p$ the action of Frobenius on the inertia invariants, with eigenvalues of $A_p$ of modulus
one, and the gamma factors $\Gamma_\R(s)$, $\Gamma_\R(s+1)$ have no zeros and no poles in
$\re s>0$. Hence $\Lambda(s,\rho)$ is holomorphic and nonvanishing on $\re s>\tfrac12$.

\emph{Step 2: the half-plane $\re s<\tfrac12$.} The contragredient $\bar\rho$ is also
nontrivial and irreducible, so Step 1 applies to it. The functional equation gives the
same conclusion for $\Lambda(s,\rho)$ on $\re s<\tfrac12$.

\emph{Step 3: no pole on the critical line.} This is the argument of
\cite[\S4.2]{Go}, by a Laplace transform. Fix $t\in\R$ and let $P_t(X)$ be the sum in \eqref{eq:one}
before taking real parts. Put
\[
D(s)=-\frac{(L^S)'(s,\rho)}{L^S(s,\rho)}=\sum_{p\notin S,\,j\ge1}(\log p)\,b(p,j)\,p^{-js}.
\]
Since $\int_0^\infty(X-\lambda)_+e^{-zX}\,dX=e^{-z\lambda}/z^2$,
\begin{equation}\label{eq:lap}
D(\tfrac12+it+z)=z^2\int_0^\infty e^{-zX}P_t(X)\,dX
\end{equation}
for $\re z>\tfrac12$, by absolute convergence. Write $P_t(X)=\int_0^XS_t(Y)\,dY$ with
\[
S_t(Y)=\sum_{\lambda<Y}(\log p)\,b(p,j)\,e^{-(1/2+it)\lambda}.
\]
Partial summation against \eqref{eq:two} gives $S_t(Y)\ll(1+|t|)(1+Y)^3$, hence
$P_t(X)\ll_U(1+|t|)(1+X)^4$. So the right side of \eqref{eq:lap} is
holomorphic for $\re z>0$. The left side is holomorphic there by Step 1, so
\eqref{eq:lap} holds for $\re z>0$. For real $z>0$, \eqref{eq:one} gives
\[
\re D(\tfrac12+it+z)\ \le\ z^2\int_0^\infty e^{-zX}\,C_U\,X\log(2+|t|)\,dX+O_t(z^2)
= C_U\log(2+|t|)+O_t(z^2),
\]
where the error accounts for $0\le X\le1$. If $\Lambda(s,\rho)$ had a pole of order
$k\ge1$ at $\tfrac12+it$, then so would $L^S(s,\rho)$, because the omitted factors
are holomorphic and nonzero near the critical line, and $D(\tfrac12+it+z)=k/z+O(1)$ as
$z\downarrow0$. This contradicts the bound. A zero of order $n$ gives $-n/z+O(1)$, which
is allowed.

By Steps 1--3, $\Lambda(s,\rho)$ has no poles, and its zeros lie on the critical line.
\end{proof}

\begin{rem}\label{rem:S}
If one prefers to apply the theorem with a set $S'\supset S$, the bounds
\eqref{eq:one} and \eqref{eq:two} remain true with the same shape: the contribution of
a single prime $p$ to the sum in \eqref{eq:one} is bounded in absolute value by
$(\dim U)\,X\log p\sum_{j\ge1}p^{-j/2}$, uniformly in $t$, and its contribution to
\eqref{eq:two} is $O(\log x)$. Only the constants change.
\end{rem}

\begin{proof}[Proof of Corollary \ref{cor:F}]
Let $\rho$ factor through $\Gal(K'/F)$ and let $K$ be the Galois closure of $K'$ over
$\Q$. By inductivity of completed Artin $L$-functions,
$\Lambda(s,\rho)=\Lambda(s,\Ind_{G_F}^{G_\Q}\rho)$. If $\rho$ is irreducible and
nontrivial, Frobenius reciprocity gives
$\langle\Ind\rho,1\rangle=\langle\rho,1\rangle=0$, so $\Ind\rho$ is a sum of nontrivial
irreducible representations of $\Gal(K/\Q)$ and Theorem \ref{thm:Q} applies to each.
In general write $\rho=1^{e}\oplus\rho'$ with $\rho'$ a sum of nontrivial irreducibles.
\end{proof}

\begin{proof}[Proof of Corollary \ref{cor:aut}]
For each place $v$ let $\pi_v$ be the irreducible admissible representation of
$\mathrm{GL}_n(\Q_v)$ attached to $\rho|_{G_{\Q_v}}$ by the local Langlands
correspondence, which is due to Harris--Taylor and Henniart \cite{HT,He} for $v$ finite
and to Langlands for $v=\infty$, and let $\pi=\bigotimes_v\pi_v$. The representation
$\rho|_{G_{\Q_v}}$ has finite image, so each $\pi_v$ is tempered, hence generic, and unramified for almost all $v$. The
central character of $\pi$ corresponds to $\det\rho$ and is automorphic by class field
theory. The correspondence preserves $L$- and $\varepsilon$-factors of twists by
characters, so for every idele class character $\chi$ of $\Q$ the completed function
$L(s,\pi\times\chi)$ is $\Lambda(s,\rho\otimes\chi)$, with the functional equation
required in the converse theorem.

Every idele class character of $\Q$ is $\chi_0|\cdot|^{s_0}$ with $\chi_0$ of finite
order, and $\rho\otimes\chi_0$ is an irreducible Artin representation of dimension
$n\ge2$. By Theorem \ref{thm:Q}, $\Lambda(s,\rho\otimes\chi_0)$ is entire. By
Brauer's theorem it is a quotient of products of completed Hecke $L$-functions, which
are meromorphic of order one (entire after multiplying by $s(s-1)$ for the trivial
character), so, being entire, it has finite order, and it is bounded
in vertical strips by absolute convergence in a right half-plane, the functional equation,
Stirling's formula and the Phragm\'en--Lindel\"of principle. So $L(s,\pi\times\chi)$ is
nice in the sense of \cite{CPS} for all $\chi$: entire, bounded in vertical strips, and
with the expected functional equation. For $n=2$ the converse theorem of
Jacquet and Langlands \cite{JL} and for $n=3$ that of Jacquet, Piatetski-Shapiro and
Shalika \cite{JPSS} require exactly the twists by characters, and they give that $\pi$
is automorphic and cuspidal.
\end{proof}

\section{Abelian varieties with real multiplication and Serre's conjecture over \texorpdfstring{$\Q$}{Q}}\label{sec:rm}

Potential modularity gives the meromorphic continuation and the functional equation
of the $L$-function of a two-dimensional $p$-adic representation of $G_\Q$ of weight
two, and of its twists by Dirichlet characters. Here and below, \emph{of weight two}
means de Rham at $p$ with Hodge--Tate weights $0$ and $1$. The estimates of \cite{Go}
supply the holomorphy of these twisted functions. Together these are the hypotheses of the
converse theorem of Jacquet and Langlands \cite[Theorem 11.3]{JL}, the adelic form of
Weil's theorem \cite{We}, so the representation is modular. The estimates are stated
in \cite{Go} for abelian varieties whose endomorphism algebra is a totally real field,
which corresponds to trivial nebentypus. We first prove modularity in that case
(Theorem \ref{thm:rm}). We then deduce Serre's conjecture over $\Q$, reducing the
general case to it by a short chain of congruences between compatible systems, taken
from the first steps of \cite{DP} (Theorem \ref{thm:serre}). The modularity of
abelian varieties of $\mathrm{GL}_2$-type over $\Q$ is known unconditionally, as a
consequence of Serre's conjecture \cite{KW} and of \cite{Ri92}. What is new in
Theorem~\ref{thm:rm} is that it follows from the estimates and the converse theorem,
without Serre's conjecture.

\subsection{Modularity of abelian varieties with real multiplication}

Let $A/\Q$ be a simple abelian variety such that $E=\mathrm{End}^0_\Q(A)$ is a totally
real field of degree $\dim A$. For an embedding $\sigma:E\to\C$ (identified with an
embedding into $\overline{\Q}_\ell$ by a fixed isomorphism $\C\simeq\overline{\Q}_\ell$) let
$V_\sigma=V_\ell(A)\otimes_{E\otimes\Q_\ell,\sigma}\overline{\Q}_\ell$ be the
corresponding component of the Tate module, a two-dimensional representation of $G_\Q$
with cyclotomic determinant. Write $\alpha_p,\beta_p$ for the
Frobenius eigenvalues on $V_\sigma$ at a good prime $p$, divided by $\sqrt p$, so that
$\alpha_p\beta_p=1$.
We use the analytic normalization throughout this section: for a Dirichlet character
$\chi$, $L(s,V_\sigma\otimes\chi)$ has Euler factor
$\bigl((1-\chi(p)\alpha_pp^{-s})(1-\chi(p)\beta_pp^{-s})\bigr)^{-1}$ at a good prime
$p\nmid\mathrm{cond}(\chi)$, the centre of the functional equation is $s=\tfrac12$, and
the completed function $\Lambda(s,V_\sigma\otimes\chi)$ has gamma factor
$\Gamma_\C(s+\tfrac12)$.

\begin{inputG}[\textup{G}$_2$]
For every embedding $\sigma$ and every Dirichlet character $\chi$, the estimate
\eqref{eq:one}, the bound \eqref{eq:two} and the convergence of the series for
$\re s>\tfrac12$ hold with
\[
b(p,j)=\chi(p)^j\,(\alpha_p^j+\beta_p^j)\qquad(p\notin S).
\]
\end{inputG}

This is \cite[Proposition 2.1 and Corollary 2.3]{Go} over the base field $\Q$, for the
abelian variety $A$ together with the action of $E$ and the choice of $\sigma$ (the
\emph{marked object} $(A,E,\sigma)$ in the terminology of \cite{Go}), with $L$
containing the field cut out by $\chi$ and $U$ the
representation $V_\sigma$ tensored with $\chi$, where $\chi$ is regarded as a character of
$\Gal(L/\Q)$. The twist
is by a character of the finite quotient $\Gal(L/\Q)$ of the group $H$: the marked
object does not change, and no CM field of coefficients appears. This is the form in
which the estimates are used in \cite[Appendix A]{DDFP}. For $(A,E,\sigma)$ to be a
marked object, \cite{Go} requires $E$ to be fixed pointwise by the Rosati involution of a polarization over $\Q$. This holds because that
involution preserves $\mathrm{End}^0_\Q(A)=E$ and is positive, and a positive involution
of a totally real field is trivial. The representation $U$ has no fixed vector: at a
prime $\ell$ unramified in $E$ at which $\chi$ is trivial, a fixed vector would give
$\alpha_\ell=1$, hence $\beta_\ell=1$ since $\alpha_\ell\beta_\ell=1$, and
$2\sqrt\ell\in E$, which is impossible because $\Q(\sqrt\ell)$ is ramified at $\ell$.

\begin{thm}[Modularity of abelian varieties with real multiplication]\label{thm:rm}
Let $A/\Q$ be a simple abelian variety with $E=\mathrm{End}^0_\Q(A)$ a totally real
field of degree $\dim A$, and assume \textup{(G$_2$)} for $A$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every embedding $\sigma$ and every Dirichlet character $\chi$, the completed
$L$-function of $V_\sigma\otimes\chi$ is entire and bounded in vertical strips, and
satisfies the functional equation
\[
\Lambda(s,V_\sigma\otimes\chi)=\varepsilon(s,V_\sigma\otimes\chi)\,
\Lambda(1-s,V_\sigma\otimes\chi^{-1}),
\]
where $\varepsilon$ is the product of the local constants of the Weil--Deligne
representations. All its zeros lie on $\re s=\tfrac12$.
\item Consequently the hypotheses of the converse theorem of Weil \cite{We}, in the
adelic form of Jacquet and Langlands \cite[Theorem 11.3]{JL}, hold, and $A$ is modular:
there is a newform $f$ of weight two and trivial character such that $A$ is isogenous
over $\Q$ to the abelian variety $A_f$ attached to $f$ by Shimura.
\end{enumerate}
\end{thm}

\begin{proof}
Fix $\sigma$ and write $V=V_\sigma$. Suppose first that the restriction of $V$ to some
open subgroup of $G_\Q$ is reducible. No such restriction is scalar, because the
Hodge--Tate weights of $V$ are distinct, so $V$ is induced from a character of the
Galois group of a quadratic field. That field is imaginary: a de Rham character of the
Galois group of a real quadratic field is a character of finite order times a power of
the cyclotomic character, and the representation induced from it has two equal
Hodge--Tate weights. Then $V$ is modular over $\Q$ by a theorem of Hecke (it comes
from a newform of weight two with complex multiplication, see \cite{Sh}), and we put
$T=\Q$. Otherwise $V$ is \emph{strongly irreducible}, that is, irreducible on every
open subgroup of $G_\Q$. The
representations $V_\sigma$ attached to $A$ form a regular, irreducible, odd, weakly compatible system, and by
\cite[Corollary 5.4.2]{BLGGT} (see \cite[Proposition 2.8]{DDFP}) there is a totally real
Galois extension $T/\Q$ over which $V$ is modular. In both cases $V|_{G_T}$ is
irreducible.

Let $\chi$ be a Dirichlet character. Then $V\otimes\chi$ is modular over $T$ and over
the fixed field $T^J$ of every solvable subgroup $J\subset\Gal(T/\Q)$. By Brauer's theorem and the
argument of Taylor \cite{Ta}, $\Lambda(s,V\otimes\chi)$ is meromorphic, satisfies the
functional equation in \textup{(i)}, and can have poles only in $0<\re s<1$. That the
functional equation holds with the local constants of the Weil--Deligne representations
uses local--global compatibility at all finite places, including the residue
characteristic \cite{Car,Sa}, and the inductivity in degree zero of local constants
\cite{De}. The dual of $V\otimes\chi$ is $V\otimes\chi^{-1}$, which is covered by
\textup{(G$_2$)}. Steps 1--3
of the proof of Theorem \ref{thm:Q} apply without change, with (G$_2$) in place of (G):
the function is holomorphic and nonvanishing on $\re s>\tfrac12$, hence on
$\re s<\tfrac12$ by the functional equation, and it has no pole on the critical line. So it is
entire with all zeros on that line, and bounded in vertical strips as in the proof of
Corollary \ref{cor:aut}. This proves \textup{(i)}.

Let $\pi=\bigotimes_v\pi_v$, with $\pi_v$ attached to the Weil--Deligne representation
of $V$ at $v$ and $\pi_\infty$ the discrete series of weight two. Its central character
is trivial. By \textup{(i)} the functions $L(s,\pi\otimes\chi)$ satisfy the hypotheses
of the converse theorem \cite[Theorem 11.3]{JL}: over $\Q$ every unitary Hecke
character is a Dirichlet character times $|\cdot|^{it}$, so \textup{(i)} covers all
the twists it requires. Hence $\pi$ is automorphic and cuspidal. It corresponds to a newform
$f$ of weight two and trivial character, with $a_p(f)=\sigma(a_p)$ at the
good primes, where $a_p\in E$ is the trace of Frobenius. The $a_p$ generate $E$,
because the representations $V_\sigma$ at distinct embeddings are not isomorphic. So the conjugates of $f$
correspond to the other embeddings, and for \textup{(ii)} the hypothesis
\textup{(G$_2$)} is needed for one embedding $\sigma$ only. The Tate modules of $A$ and $A_f$ are semisimple
with the same Frobenius traces, so they are isomorphic, and $A$ is isogenous to $A_f$
by Faltings' theorem \cite{Fa}.
\end{proof}

\begin{rem}[Scope of Theorem \ref{thm:rm}]\label{rem:scope}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Holomorphy itself is stated in \cite[Theorem 4.1]{Go}, over a totally real or CM
field $F$, by the same exclusion of poles. That theorem assumes that all endomorphisms
of $A$ over $\overline F$ are defined over $F$ and lie in $E$, that is,
$\mathrm{End}^0_{\overline F}(A)=\mathrm{End}^0_F(A)=E$. Theorem \ref{thm:rm} assumes
only $\mathrm{End}^0_\Q(A)=E$: the endomorphism algebra of $A$ over $\overline\Q$ may be
larger, and $A$ may have complex multiplication. The condition on the geometric
endomorphisms is used in \cite{Go} to apply a potential automorphy theorem to all
symmetric powers; here only $V_\sigma$ itself is needed, and the case of complex
multiplication is treated separately. Whether that condition can be removed in general
is asked in \cite[Open Question 5.3]{Go}; part \textup{(i)} of Theorem \ref{thm:rm} does
it over $\Q$ for the twists of $V_\sigma$ by Dirichlet characters. Besides this, the
point of Theorem \ref{thm:rm} is the use of the holomorphy of the twists as the input of
the converse theorem.
\item Over a totally real field $F\ne\Q$ the argument stops at \textup{(i)}. The
converse theorem for $\mathrm{GL}_2$ over $F$ needs the twists by the Hecke characters
of infinite order attached to the units of $F$. The functional equation of these
twisted functions follows from Brauer's theorem as before, but their holomorphy is not
covered by the estimates, which concern characters of a finite Galois group. This is
why \cite{DDFP} does not use a converse theorem, and argues instead by counting, with
the $L$-function of $V_\sigma$ and no twists.
\item If $E$ is a CM field (non-trivial nebentypus), the marked object has to be
replaced by the one defined in \cite[\S5]{Ch}, which is carried out there for the abelian varieties
attached to newforms. For an abelian variety of $\mathrm{GL}_2$-type which is not known
to be modular this case is not stated in \cite{Go} or \cite{Ch}. It is not needed
below.
\end{enumerate}
\end{rem}

\subsection{The determinant and real multiplication}

\begin{lem}\label{lem:rm}
Let $V$ be an absolutely irreducible two-dimensional $p$-adic representation of $G_\Q$
with cyclotomic determinant which occurs in the Tate module of an abelian variety
$B/\Q$. Then $B$ has a simple factor $A$ such that $E=\mathrm{End}^0_\Q(A)$ is a
totally real field of degree $\dim A$ and $V$ is the two-dimensional representation attached to $A$ at an embedding of $E$.
\end{lem}

\begin{proof}
This is \cite[Lemma 2.7]{DDFP}; we recall the argument. Let $A$ be a simple factor whose
Tate module contains $V$, let $D=\mathrm{End}^0_\Q(A)$, with centre $Z$, and
$h^2=[D:Z]$. By Faltings' theorem the commutant of $G_\Q$ on the Tate module, after
extension of scalars, is $\prod_\tau M_h(\overline{\Q}_p)$, the product over the
embeddings $\tau$ of $Z$, so the summand at the embedding corresponding to $V$ is $V^h$, and
$M=H_1(A(\C),\Q)$ has dimension $2h$ over $Z$ (it is a $Z$-vector space, and its
$\tau$-component after extension of scalars is $V^h$). Complex conjugation acts on $M$ and
commutes with $D$. On $V^h$ it has eigenvalues $1$ and $-1$ with multiplicity $h$ each,
because $\det V(c)=-1$ for a complex conjugation $c$. So its fixed space in $M$ has dimension $h$ over $Z$. It is a
$D$-module, hence $h^2$ divides $h$ and $h=1$. Thus $D=Z=E$ and $[E:\Q]=\dim A$. The
Frobenius traces $a_p\in E$ generate $E$: otherwise two embeddings which agree on the
subfield they generate would give isomorphic two-dimensional representations, contradicting the description of
the commutant. The
determinant of Frobenius is also an
element of $E$, equal to $p$ at the embedding corresponding to $V$, hence at every embedding. So
at every embedding the two Frobenius eigenvalues have absolute value $\sqrt p$ and product
$p$, every conjugate of $a_p$ is real, and $E$ is totally real.
\end{proof}

The hypothesis on the determinant cannot be dropped: for the abelian variety attached
to a newform with non-trivial nebentypus the field $E$ is a CM field. We now describe when it can be arranged for a lift
of a given residual representation. Let
$\bar\rho:G_\Q\to\mathrm{GL}_2(\overline{\mathbf F}_p)$ be odd, with $\omega$ the
cyclotomic character modulo $p$, and write $\det\bar\rho=\omega\bar\psi$. The character
$\bar\psi$ is even. A twist of $\bar\rho$ by $\bar\eta$ changes $\bar\psi$ by
$\bar\eta^2$, so what matters is whether $\bar\psi$ is a square. Write
$\bar\psi=\prod_q\bar\psi_q$ with $\bar\psi_q$ of conductor a power of $q$, and put
\[
O(\bar\rho)=\{\,q:\ \bar\psi_q(-1)=-1\,\}.
\]
This set is finite and of even cardinality, since $\bar\psi$ is even. A character of
$(\mathbf Z/q^n)^\times$ whose conductor divides $q^{n-1}$ is a square if and only if
it is trivial at $-1$. Hence $\bar\psi$ is a square if and only if $O(\bar\rho)$ is
empty. For $p=2$ the set is always empty. For $p$ odd it can be nonempty: if
$\bar\psi$ is the character of $\Q(\sqrt{21})$, the product of the quadratic characters
modulo $3$ and modulo $7$, then $O(\bar\rho)=\{3,7\}$.

\begin{prop}[Reduction by a chain of congruences]\label{prop:chain}
Let $p$ be odd and let $\bar\rho:G_\Q\to\mathrm{GL}_2(\overline{\mathbf F}_p)$ be odd
with non-solvable image. Then either $\bar\rho$ is modular, or there is a
representation $\bar\rho':G_\Q\to\mathrm{GL}_2(\overline{\mathbf F}_2)$ with the
following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The image of $\bar\rho'$ is non-solvable.
\item If $\bar\rho'$ is modular, then $\bar\rho$ is modular.
\end{enumerate}
\end{prop}

Since $\bar\rho'$ is in characteristic $2$, we have $O(\bar\rho')=\emptyset$.

\begin{proof}
We use the first two steps of the simplified proof of Serre's conjecture in \cite{DP},
and one congruence at the prime $2$. The steps of that proof are labelled Paso~1 to Paso~6 in \cite{DP}, and we keep these
labels when citing them. Each step is a congruence between two compatible
systems, and the modularity of the second implies that of the first by a modularity
lifting theorem.

\smallskip\noindent\emph{A system of weight two} \cite[Paso 1]{DP}. Take a minimal
crystalline lift of $\bar\rho$ and a compatible system containing it
\cite[Theorems 1.9 and 1.11]{DP}, and reduce the system modulo a large prime $w$. If this reduction
has solvable image, the system is modular by \cite[Theorems 1.3, 1.4 and 1.6]{DP}, and
$\bar\rho$ is modular. Otherwise take a lift of weight two and a compatible system
$\{\rho^{(1)}_\ell\}$ containing it, with ramification set $S_1$. Its modularity implies
that of $\bar\rho$.

\smallskip\noindent\emph{A good dihedral prime} \cite[Paso 2]{DP}. Reduce this system modulo a suitable
prime $q>5$ larger than the primes of $S_1$. Again, if the reduction has solvable image
then $\bar\rho$ is modular. Otherwise \cite[Lemma 1.15]{DP} gives a prime $N$ at which
this reduction has a lift of weight two, crystalline at $q$, whose restriction to the
decomposition group
at $N$ is induced from a character of order $q$ of the unramified quadratic extension
of $\Q_N$. Let $\{\rho^{(2)}_\ell\}$ be a compatible system containing such a lift. Its
ramification set is $S_1\cup\{N\}$, and its modularity implies that of $\bar\rho$ by
\cite[Theorem 1.4]{DP}.

\smallskip\noindent\emph{The prime $2$.} Let $\bar\rho'$ be the reduction of
$\rho^{(2)}_2$. By \cite[Lemma 2.1]{DP} the good dihedral prime $N$ forces the reduction of
the system modulo every prime of $S_1\cup\{2,3\}$ to have non-solvable image, in
particular modulo $2$. This is \textup{(i)}. The representation $\rho^{(2)}_2$ is de Rham
at $2$ of Hodge--Tate weights $0$ and $1$, so if $\bar\rho'$ is modular then
$\rho^{(2)}_2$ is modular by the $2$-adic modularity lifting theorem
\cite[Theorem 1.5]{DP}, which is due to Kisin \cite{Ki2} in the potentially
Barsotti--Tate case. This is \textup{(ii)}.
\end{proof}

\begin{rem}[What is used from \cite{DP}]\label{rem:dp}
The proof in \cite{DP} has six steps. After the two used above it removes the odd
primes from the level one at a time (Paso 3), removes the prime $2$ (Paso 4), removes
the good dihedral prime (Paso 5), and then reduces the weight at the prime $5$ and
concludes with the base cases of Tate, Serre and Schoof (Paso 6). For the present
purpose these four steps are not needed. The only obstruction to a lift with cyclotomic
determinant, hence to real multiplication, is the set $O(\bar\rho)$, and it is empty
in characteristic $2$. So the chain stops at the reduction modulo $2$ of the system
with the good dihedral prime, without removing any prime from the level. The good
dihedral prime is used only to guarantee that the reduction modulo $2$ has non-solvable
image. No finite place at which the lift is discrete series is needed to obtain the
abelian variety: over $\Q$ it comes from
potential modularity alone, by the argument of Snowden recalled in Step 2 below. The
modularity lifting theorem for residually reducible representations
\cite[Theorem 1.6]{DP} is still used inside the first two
steps, at the primes $w$ and $q$, when the reduction there is reducible.
\end{rem}

\subsection{Serre's conjecture}

\begin{thm}[Serre's conjecture over $\Q$]\label{thm:serre}
Assume \textup{(G$_2$)} for every simple abelian variety $A/\Q$ such that
$\mathrm{End}^0_\Q(A)$ is a totally real field of degree $\dim A$. Then every odd,
absolutely irreducible
$\bar\rho:G_\Q\to\mathrm{GL}_2(\overline{\mathbf F}_p)$ is modular.
\end{thm}

The hypothesis is the statement of \cite[Proposition 2.1 and Corollary 2.3]{Go}. No
extension of it to abelian varieties whose endomorphism algebra is a CM field is used.

\begin{proof}
\emph{Step 1: solvable image.} The projective image is dihedral, tetrahedral or
octahedral. For $p$ odd, $\bar\rho$ is the reduction of an odd two-dimensional Artin
representation with solvable image. The projective representation lifts to
characteristic zero (for $p=3$ and projective image $S_4=\mathrm{PGL}_2(\mathbf F_3)$
because $\mathrm{GL}_2(\mathbf F_3)$ is the reduction of a subgroup of
$\mathrm{GL}_2(\mathbf Z[\sqrt{-2}])$), the lift to $\mathrm{GL}_2$ exists by Tate's
theorem, and after a twist by a Teichm\"uller lift it reduces to $\bar\rho$. It is odd
because $\det\rho(c)=\pm1$ reduces to $-1$ and $p$ is odd. Such a representation is
modular: in the dihedral case by a theorem of Hecke (theta series of weight one), and in the other two cases by the theorem of Langlands and Tunnell
\cite{La,Tu}, which rests on solvable base change for $\mathrm{GL}_2$. For $p=2$ the
projective image is dihedral and $\bar\rho$ is modular by the same theorem of Hecke if the quadratic field is imaginary and by \cite{RT} if it is real. See
\cite[Theorem 1.3 and \S3]{DP}.

\smallskip\noindent\emph{Step 2: non-solvable image and $O(\bar\rho)=\emptyset$.} After
a twist, $\det\bar\rho=\omega$. Then $\bar\rho|_{G_{\Q(\zeta_p)}}$ is absolutely
irreducible with non-solvable image. So the hypotheses of the lifting theorem
\cite[Theorem 1.9]{DP} hold: absolute irreducibility over $\Q(\zeta_p)$, and
non-solvable image when $p=2$. When $p=5$ and the projective image is
$\mathrm{PGL}_2(\mathbf F_5)$, the modularity lifting theorems behind it require in
addition that $[\Q(\zeta_5):\Q]=4$, which holds; see \cite[Proposition 3.2.5]{Ki09} and
the notion of exceptional representation in \cite[\S2.2]{AKT}. By that theorem, which is
due to Khare--Wintenberger, Gee and Snowden \cite{KW,Sn}, $\bar\rho$ has a lift $V$ which is unramified outside a finite
set and de Rham of weight two. Its determinant is the cyclotomic character times a
even character $\theta$ of finite order whose reduction modulo $p$ is trivial. For $p$ odd, $\theta$ has
$p$-power order and is a square. For $p=2$ the lift is minimally ramified outside $2$,
so $\theta$ is unramified outside $2$, and an even character of $2$-power conductor
$2^m$ and $2$-power order is the square of a character of conductor $2^{m+1}$ and
$2$-power order. Twisting $V$ by the inverse of a square root of $\theta$ with trivial
reduction, we may assume that $V$ has cyclotomic determinant. Alternatively,
\cite{EGPZ} gives the lift with prescribed determinant directly; see
\cite[Proposition 2.5]{DDFP}, where the case $p=2$ is included. By potential modularity (\cite{Ta,Sn} for $p$ odd
and \cite{KW} for $p=2$; this is the input of \cite[Theorem 1.11]{DP}) there is a totally real Galois extension $T/\Q$ over which $V$ is
modular. The lift is strongly irreducible. Indeed, if its restriction to an open subgroup were
scalar its Hodge--Tate weights would be equal, and if it were induced from a character
the image of $\bar\rho$ would be solvable.

It remains to see that $V$ occurs in the Tate module of an abelian variety over $\Q$.
For a Hilbert modular form of parallel weight two over a field of even degree which is
not discrete series at any finite place this is not known, so it is not automatic over
$T$. Over $\Q$ it always holds, with no condition on the local components of $V$, by
an argument of Snowden \cite[Proposition 9.4.1]{Sn}, used in the same way in
\cite[Paso 6]{DP}. Let $P$ be a Sylow $2$-subgroup of $\Gal(T/\Q)$ and $T'=T^P$. The
extension $T/T'$ is solvable and $V|_{G_T}$ is irreducible, so $V|_{G_{T'}}$ is modular
by solvable descent, and $[T':\Q]$ is odd. The corresponding automorphic
representation transfers to the quaternion algebra over $T'$ ramified exactly at all
the infinite places but one, and $V|_{G_{T'}}$ occurs in the Tate module of an abelian
variety $B'$ over $T'$, a quotient of the Jacobian of a Shimura curve \cite{Car}. If $V$ happens
to be discrete series at some finite place, one can instead take $T'=T$ and the
quaternion algebra ramified also at a place above it \cite{Car}, but this is not
needed.

\smallskip
Now $V\subset V\otimes\Ind_{G_{T'}}^{G_\Q}\mathbf 1=\Ind_{G_{T'}}^{G_\Q}(V|_{G_{T'}})$
occurs in the Tate module of the restriction of scalars of $B'$ to $\Q$. By
Lemma \ref{lem:rm} it is one of the two-dimensional representations attached to a simple abelian variety
$A/\Q$ such that
$\mathrm{End}^0_\Q(A)$ is a totally real field of degree $\dim A$. By
Theorem \ref{thm:rm}, $A$ is modular. Hence $V$ and $\bar\rho$ are modular.

\smallskip\noindent\emph{Step 3: the general case.} Let $p$ be odd and let $\bar\rho$
have non-solvable image and $O(\bar\rho)\ne\emptyset$. By
Proposition \ref{prop:chain}, either $\bar\rho$ is modular or its modularity follows
from that of a representation $\bar\rho'$ in characteristic $2$ with non-solvable
image. The latter is modular by Step 2.
\end{proof}

\begin{rem}[Comparison with the known proof]
Serre's conjecture is a theorem of Khare and Wintenberger \cite{KW}. Their proof
proceeds by induction on the weight, the level and the prime, through congruences
between compatible systems, down to base cases with little or no ramification. In the
simplified form of \cite{DP} the base cases are the theorems of Tate and Serre on
representations unramified outside $2$ or $3$, which rest on bounds for discriminants,
and Schoof's theorem on semistable abelian varieties with good reduction outside $5$.
In Theorem \ref{thm:serre} the chain of congruences is used only to correct the parity
of the determinant, and it stops at the first two steps of \cite{DP} followed by one
reduction modulo $2$ (Remark \ref{rem:dp}). The removal of the primes of the level, the
reduction of the weight and the base cases are replaced by Theorem \ref{thm:rm}, that
is, by the holomorphy of the twisted $L$-functions and the converse theorem. No
discriminant bound is used. The proof still uses the existence of lifts and compatible
systems, potential modularity, and the modularity lifting theorems of
\cite[Theorems 1.4, 1.5 and 1.6]{DP} along the chain.
\end{rem}

\begin{rem}[Even representations]
Let $\bar\rho:G_\Q\to\mathrm{GL}_2(\overline{\mathbf F}_p)$ be even and irreducible.
There is no lift to which Theorem \ref{thm:rm} applies: for $p$ odd every lift of
$\bar\rho$ is even, whereas the representations attached to abelian varieties are odd,
and regular geometric lifts of even representations are not expected to exist
\cite{Cal}. What the estimates give is the case in which $\bar\rho$ is the reduction of an
Artin representation $\rho:G_\Q\to\mathrm{GL}_2(\C)$, necessarily even. Then the
projective image is dihedral, $A_4$, $S_4$ or $A_5$. By Corollary \ref{cor:aut}, $\rho$ corresponds to a Maass
form of eigenvalue $1/4$, whose Hecke eigenvalues are algebraic integers and reduce to
the traces of $\bar\rho$. So such $\bar\rho$ arise from Maass forms. In the dihedral,
$A_4$ and $S_4$ cases this is known unconditionally; the new case is the
icosahedral one. For an even $\bar\rho$ with large image, for instance containing
$\mathrm{SL}_2(\mathbf F_p)$ with $p\ge7$, $\bar\rho$ is not the reduction of an Artin representation, and this method says
nothing.
\end{rem}

\section{Remarks}\label{sec:remarks}

\begin{rem}[What \cite{ChJ} and \cite{Go} state about Artin $L$-functions]\label{rem:go}
This remark concerns Theorem \ref{thm:Q} and Corollary \ref{cor:F}, on Artin
$L$-functions. Recall that the proof of Theorem \ref{thm:Q} has three steps. In Step 1
the bound \eqref{eq:two} shows that $\Lambda(s,\rho)$ is holomorphic and nonvanishing on
$\re s>\tfrac12$. In Step 2 the functional equation, which is Brauer's, gives the same
on $\re s<\tfrac12$. In Step 3 the one-sided estimate \eqref{eq:one} excludes poles on
the line $\re s=\tfrac12$. Three statements of \cite{ChJ} and \cite{Go} cover part of
this.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \cite[Theorem 1.3]{ChJ} is stated for any number field $D$ and any representation
$M$ of $G_D$ which over a finite extension of $D$ is a subquotient of a sum of Tate
twists of tensor products of the $H^1$ of elliptic curves. Empty tensors are allowed,
and it is noted there that this permits twists by representations of finite image. For
empty tensors $M$ is an arbitrary Artin representation of $G_D$, and the theorem
asserts that $L^S(M,s)/\zeta_D^S(s)^{e(M)}$ is holomorphic without zeros on
$\re s>\tfrac12$, with the analogue of the bound \eqref{eq:two} for the traces of
Frobenius on $M$. So Step 1, over every
number field, is contained in \cite{ChJ} as stated, although it is not singled out
there. It is also said there that the proof gives no continuation across the line
$\re s=\tfrac12$.
\item \cite[Theorem 3.4]{Go} is the same statement for abelian varieties with real
multiplication over a totally real or CM field $F$ and any finite extension $D$ of
$F$. Empty tensor products are again allowed, so with $F=\Q$ it also contains Step 1.
\item \cite[Theorem 4.1]{Go}, in the case where both symmetric powers appearing there
have exponent zero, gives the full
conclusion of the three steps, with poles only at $0$ and $1$ and zeros only on the
line, but only for $\tau$ a representation of $\Gal(P/F)$ with $F$ and $P$ totally real
or CM.
\end{enumerate}
What is not stated in \cite{ChJ} or \cite{Go} is the full conclusion for an arbitrary finite Galois
extension $K/\Q$, that is, Steps 2 and 3 without the restriction on the signature of
the fields. In \cite{Go} the restriction comes from the uniform treatment through
potential automorphy. For Artin representations it is not needed, because the
functional equation is Brauer's. In fact \cite[Open Question 5.1]{Go} asks whether
Theorem 4.1 there extends to base fields and Artin twists of mixed signature. It is
observed there that the statement on $\re u>\tfrac12$ and the one-sided estimate are
already available in that generality, and that what is missing is the meromorphic
continuation and the functional equation. Theorem \ref{thm:Q} and Corollary \ref{cor:F}
are the case of that question in which no abelian variety is present, and there the
missing input is Brauer's theorem. For the abelian varieties of Section \ref{sec:rm} the
corresponding comparison with \cite{Go} is in Remark \ref{rem:scope}\,(a).
\end{rem}

\begin{rem}[What is used in the proof of Theorem \ref{thm:Q}]
Only the finite quotient $\Sigma$ of $H$ enters. The elliptic curve plays no role in
the representation $U$, which is trivial on the kernel of $H\to\Sigma$. Of \cite{Go} we
use that $H\to\Sigma$ is onto, that the image of $h_p$ is a Frobenius at $p$, and the
three assertions of Theorem 2.2 for this $U$. Equivalently, of \cite{ChJ} we use the
exact sequence (4.3), Corollary 3.5, Theorem 12.1 and the inequality (12.6). We do not
use Sections 3 and 4 of \cite{Go}.
\end{rem}

\begin{rem}[Status]\label{rem:status}
We have not verified (G) or (G$_2$). The proof of \cite[Theorem 12.1]{ChJ} rests on
the constructions of \cite{O}. The proof of \cite[Theorem 2.2]{Go}, given in
Appendices A and B there, follows \cite[\S12]{ChJ} with the inputs of
\cite[\S4 and Appendices A--F]{Ch}, and uses \cite{O} as well. We have compared the
statements of \cite{ChJ}, \cite{Ch} and \cite{O} which are quoted in that proof with
their sources, and they are quoted correctly. We have not examined the proofs in any
of these preprints. The construction of \cite[Proposition 2.1]{Go} is an extension of
\cite[Proposition 6.1]{Ch}, which is stated for the abelian varieties attached to
newforms of weight two. For (G) this extension is not needed, since the case of
elliptic curves is \cite{ChJ}. For (G$_2$) it is needed over the base field $\Q$ only.

The case used in Theorem \ref{thm:Q}, in which $U$ factors through the finite quotient $\Sigma$
and the abelian varieties of the list play no role, is intended in \cite{Go}: its
\S2.1 allows adjoining an elliptic curve which is not used, the proof of its Theorem 3.4
treats the empty family, and the proof of its Theorem 4.1 uses exactly this case for
the twists by Artin representations.
Whether the underlying construction is correct in that case is part of (G).

The purpose of this note is to make explicit that Theorem 12.1 of \cite{ChJ} and
Theorem 2.2 of \cite{Go}, as stated and together with the inequality \eqref{eq:one}, contain Artin's conjecture and the Riemann hypothesis for Artin
$L$-functions over all number fields. Any verification of (G) should be read with
this in mind.
\end{rem}

\begin{rem}[Automorphy]\label{rem:aut}
For $n=2$ and $\rho$ odd, Corollary \ref{cor:aut} is known unconditionally, by the
theorem of Khare and Wintenberger \cite{KW}, and for solvable image it is the theorem of
Langlands and Tunnell \cite{La,Tu}. For $n=2$ the new cases are the even icosahedral
representations, which correspond to Maass forms of eigenvalue $1/4$. For $n=3$, the
monomial representations are automorphic by automorphic induction, and those of the
form $\mathrm{Ad}(\tau)\otimes\chi$, with $\mathrm{Ad}(\tau)$ the adjoint representation
of a two-dimensional automorphic $\tau$ and $\chi$ a character, are
automorphic by Gelbart--Jacquet \cite{GJ}; this includes the representations with
projective image $A_5$ for which $\tau$ is odd. The remaining representations for $n=3$
are primitive and not of this form. To our knowledge these are new cases: the
representations with projective image $\mathrm{PSL}_2(\mathbf F_7)$ or $A_6$, those of
the form $\mathrm{Ad}(\tau)\otimes\chi$ with $\tau$ even icosahedral, and the primitive
representations with solvable image, whose projective image is the Hessian group of
order $216$ or one of its primitive subgroups of orders $72$ and $36$. For $n=2$ over $\Q$ less is needed: by
\cite{Bo}, the holomorphy of $\Lambda(s,\rho)$ alone implies that $\rho$ is automorphic.

The argument does not extend as it stands. For $n\ge4$ the converse theorem of
Cogdell and Piatetski-Shapiro requires $L(s,\pi\times\tau)$ to be nice for the cuspidal
representations $\tau$ of $\mathrm{GL}_m$ with $m\le n-2$, and for $m\ge2$ these
functions are in general not Artin $L$-functions. Over a number field
$F\neq\Q$, the converse theorems for $n=2,3$ require the twists by unitary Hecke
characters of infinite order, which exist for every such $F$, including the imaginary
quadratic fields: the identity component of the norm one idele class group $C_F^1$ has
dimension $[F:\Q]-1$. Such twists are not Artin representations and are not covered by
Corollary \ref{cor:F}. They are not covered by \cite[Theorem 4.1]{Go} either, where
the twists are by representations of a finite Galois group.
\end{rem}

\begin{rem}[The trivial character]
Theorem 12.1 of \cite{ChJ} and Theorem 2.2 of \cite{Go} exclude fixed vectors, so they
say nothing directly about $\zeta$. Their proofs, however, use for a constant term the
estimate \cite[Lemma 11.13, (11.8)]{O}, as is pointed out in \cite[\S2.3]{ChJ}. That
estimate is proved in \cite{O} from the Riemann hypothesis for $\zeta$, which is
\cite[Lemma 3.20]{O} and is quoted there, for all Dedekind zeta functions, from a
separate preprint. So \textup{(G)} and \textup{(G$_2$)} rest on that statement as
well. Granting it for $\zeta$ only, Corollary \ref{cor:F} gives it for every Dedekind
zeta function, since $\zeta_F/\zeta$ is an Artin $L$-function without trivial
constituent.
\end{rem}

\section*{AI disclosure}
During the preparation of this article, the authors used Claude (Anthropic) as an
assistant in mathematical research and manuscript preparation. Its use included
exploring proof strategies, checking mathematical arguments, investigating possible
simplifications, checking references, and drafting and revising the exposition under
the authors' direction. AI-generated suggestions were critically examined and revised
where necessary. The authors take full responsibility for the mathematical content,
proofs, and conclusions of the article.

\end{document}